\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\definecolor{ink}{HTML}{1F2A44}
\definecolor{stepc}{HTML}{2E86C1}
\definecolor{jumpc}{HTML}{C0392B}
\definecolor{newv}{HTML}{F5B041}
\definecolor{soft}{HTML}{EAF2F8}
\definecolor{grid}{HTML}{D5D8DC}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Sm}{\textsc{s}}
\newcommand{\Jm}{\textsc{j}}

\tikzset{
  vtx/.style={circle, draw=ink, thick, fill=white, inner sep=0pt, minimum size=15pt, font=\footnotesize},
  newvtx/.style={vtx, fill=newv!60},
  arr/.style={-{Stealth[length=5pt]}, thick, ink},
  lp/.style={-{Stealth[length=5pt]}, thick, ink, looseness=7},
}

\title[The factorial tree: a bijective proof]{The factorial tree and digraphs of paths and cycles:\\ a bijective proof}
\author{Vamshi Jandhyala}
\date{28 November 2026}

\begin{document}

\begin{abstract}
Stanley's factorial tree carries a polynomial label at each vertex, and the labels at height $n$ add up to
$g_n(q)=\sum_G q^{u(G)}$, the sum over all directed graphs on $n$ vertices made of directed paths and cycles, where
$u(G)$ is the number of paths. Stanley asks for a direct combinatorial proof. We give a bijection that matches, one for
one, the terms of the labels with these graphs, sending the power of $q$ to the number of paths. The same bijection
also sends a second, simple statistic, read from the vertex and the walk together, to the number of cycles, so it proves a two-variable refinement.
\end{abstract}

\maketitle

\section{The question}

Here is a tree that grows faster and faster. Its root sits at height $0$; a vertex at height $m$ has $m+1$ children. So
there is one vertex at height $1$, two at height $2$, six at height $3$, and $n!$ at height $n$. Stanley labels the
vertices with polynomials in $q$ as follows \cite[Ch.~1, Problem 23]{St}. Write $\omega(t)$ for the label of a vertex $t$. The root has label $1$. If $t$ is a vertex
at height $m$ and $t=t_0,t_1,\dots,t_m$ is the path from $t$ down to the root, then the $i$-th child of $t$, for
$1\le i\le m+1$, has label
\[
  \omega(t)+q\,\omega(t_{i-1}).
\]
In words: a child copies its parent's label and adds $q$ times the label of one ancestor of its own choosing (the
parent itself, the grandparent, and so on down to the root). Figure~\ref{fig:tree} shows the first four levels.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  lab/.style={draw=ink, rounded corners=2pt, fill=soft, font=\footnotesize, inner sep=3pt},
  level distance=1.35cm, edge from parent/.style={draw=ink, thick}]
  \node[lab] (r) at (0,0) {$1$};
  \node[lab] (a) at (0,1.3) {$1+q$};
  \node[lab] (b1) at (-3.2,2.6) {$(1+q)^2$};
  \node[lab] (b2) at (3.2,2.6) {$1+2q$};
  \node[lab] (c1) at (-5.4,4.1) {$(1+q)^3$};
  \node[lab] (c2) at (-3.2,4.1) {$1+3q+2q^2$};
  \node[lab] (c3) at (-1.0,4.1) {$1+3q+q^2$};
  \node[lab] (c4) at (1.0,4.1) {$1+3q+2q^2$};
  \node[lab] (c5) at (3.2,4.1) {$1+3q+q^2$};
  \node[lab] (c6) at (5.4,4.1) {$1+3q$};
  \foreach \u/\v in {r/a,a/b1,a/b2,b1/c1,b1/c2,b1/c3,b2/c4,b2/c5,b2/c6} { \draw[ink, thick] (\u) -- (\v); }
  \foreach \y/\h in {0/0,1.3/1,2.6/2,4.1/3} { \node[font=\scriptsize, ink, anchor=east] at (-6.6,\y) {height $\h$}; }
\end{tikzpicture}
\caption{The first four levels of the factorial tree, growing upwards. The labels at height $3$ add up to
$6+18q+9q^2+q^3$.}
\label{fig:tree}
\end{figure}

Now for the other side. Consider directed graphs on the vertex set $\{1,\dots,n\}$ in which every vertex has at most one
arrow going out and at most one arrow coming in. Following the arrows from any vertex, you either come back to where
you started (a \emph{cycle}; a loop at one vertex counts) or you stop at a vertex with no arrow out (a \emph{path}; a
lone vertex with no arrows counts as a path). So every such graph is a collection of disjoint paths and cycles. Write
$G_n$ for the set of these graphs and $u(G)$ for the number of paths in $G$, and put
\[
  g_n(q)=\sum_{G\in G_n}q^{u(G)} .
\]
For $n=1$ there are two graphs, a lone vertex and a loop, so $g_1(q)=q+1$. For $n=2$ there are seven
(Figure~\ref{fig:g2}), and $g_2(q)=2+4q+q^2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
  \newcommand{\pair}[3][1]{\node[vtx] (#2a) at (#3,0) {1}; \node[vtx] (#2b) at (#3+#1,0) {2};}
  \pair{g1}{0}  \path (g1a) edge[arr, loop above, min distance=7mm] (g1a); \path (g1b) edge[arr, loop above, min distance=7mm] (g1b);
  \pair[1.3]{g2}{1.9}  \draw[arr] (g2a) to[bend left=40] (g2b); \draw[arr] (g2b) to[bend left=40] (g2a);
  \pair{g3}{4.6} \draw[arr] (g3a) -- (g3b);
  \pair{g4}{6.6} \draw[arr] (g4b) -- (g4a);
  \pair{g5}{8.6} \path (g5a) edge[arr, loop above, min distance=7mm] (g5a);
  \pair{g6}{10.6} \path (g6b) edge[arr, loop above, min distance=7mm] (g6b);
  \pair{g7}{13.2}
  \node[font=\scriptsize] at (1.5,-0.8) {no paths: $q^0$};
  \node[font=\scriptsize] at (8.1,-0.8) {one path each: $q^1$};
  \node[font=\scriptsize] at (13.7,-0.8) {two paths: $q^2$};
  \draw[grid] (3.8,-1) -- (3.8,1.1); \draw[grid] (12.4,-1) -- (12.4,1.1);
\end{tikzpicture}
\caption{The seven graphs in $G_2$, grouped by the number of paths: $g_2(q)=2+4q+q^2$.}
\label{fig:g2}
\end{figure}

Check this against the tree: the two labels at height $2$ are $(1+q)^2$ and $1+2q$, which add up to $2+4q+q^2$. At height
$3$ the labels add up to $6+18q+9q^2+q^3$, and $G_3$ has $6$ graphs with no path (the permutations of
three things), $18$ with one, $9$ with two and $1$ with three: a graph with $p$ paths has $3-p$ arrows, and choosing
their tails, their heads and a matching between them gives $\binom3p^2(3-p)!$. Stanley's problem is to show that this always happens.

\begin{theorem}[Stanley's Problem 23(a)]\label{thm:main}
For every $n\ge0$, the labels at height $n$ of the factorial tree add up to $g_n(q)$.
\end{theorem}

Stanley derives the exponential generating function $\sum_{n\ge0}g_n(q)x^n/n!=e^{qx/(1-x)}/(1-x)$ from the exponential formula and asks for a
proof of the identity, and part (b) of his problem, rated $[5-]$, asks: \emph{is there a direct combinatorial proof (e.g., no generating
functions)?} The case $q=1$ is a problem of Ulam, solved by Kac \cite{Kac} in a probabilistic form, and Stanley notes
that Kac's proof extends to all $q$. A counting proof without generating functions can also be read off from recent
work of Wallner on compressed trees \cite{Wa}, which counts the same walks by a marking argument (Remark~2 of
Section~\ref{sec:remarks}). What we add is a bijection: each walk goes to one specific graph.

Here is the plan. A label is a polynomial with nonnegative integer coefficients, so it counts something, and in
Section~\ref{sec:paths} we say what: walks down the tree, with one factor $q$ for each jump. Then in
Section~\ref{sec:bijection} we build, by taking one vertex at a time, a bijection from these walks to the graphs in
$G_n$ that turns jumps into paths. Section~\ref{sec:example} works an example, and Section~\ref{sec:cycles} shows that
the same bijection also keeps track of the cycles.

\section{What a label counts}\label{sec:paths}

\subsection*{Vertices as sequences}
Climbing from the root to a vertex at height $n$ means choosing, at each height $m-1$, one of the $m$ children. It is
convenient to record the choice by the height of the ancestor that the child adds: the $i$-th child of a vertex at
height $m-1$ adds $q$ times the label of the ancestor at height $(m-1)-(i-1)=m-i$. Write $j_m=m-i$. Then a vertex at
height $n$ is the same thing as a sequence
\[
  j=(j_1,j_2,\dots,j_n),\qquad 0\le j_m\le m-1,
\]
and there are $1\cdot2\cdots n=n!$ of them. If $a_m$ denotes the label of the vertex at height $m$ on the way up, the
rule says
\[
  a_0=1,\qquad a_m=a_{m-1}+q\,a_{j_m}\quad(1\le m\le n).
\]
For example $j=(0,1)$ gives $a_1=1+q$ and $a_2=(1+q)+q(1+q)=(1+q)^2$, while $j=(0,0)$ gives $a_2=(1+q)+q\cdot1=1+2q$.

\subsection*{Walks down}
Fix $j$. Imagine standing at $n$ and walking down to $0$. When you are at $m\ge1$ you may either \emph{step} down to
$m-1$ or \emph{jump} down to $j_m$. Call such a route a \emph{down-walk}, and write it as a word in \Sm\ (step) and
\Jm\ (jump). Figure~\ref{fig:walks} shows the possibilities for $j=(0,1)$.

\begin{lemma}\label{lem:walks}
The label $a_n$ of the vertex $j$ is $\sum_P q^{J(P)}$, the sum over all down-walks $P$ from $n$ to $0$, where $J(P)$
is the number of jumps in $P$.
\end{lemma}

\begin{proof}
Write $d_m$ for the sum of $q^{J(P)}$ over the down-walks from $m$ to $0$. From $0$ there is one down-walk, the empty
one, so $d_0=1$. A down-walk from $m\ge1$ either begins with a step, after which it is a down-walk from $m-1$, or begins
with a jump, which contributes a factor $q$ and leaves a down-walk from $j_m$. So $d_m=d_{m-1}+q\,d_{j_m}$. This is the
rule for $a_m$, with the same starting value, so $d_m=a_m$ for every $m$.
\end{proof}

One point deserves care: when $j_m=m-1$, a step and a jump from $m$ both land on $m-1$, but they are different moves,
and they are counted separately (one has weight $1$, the other $q$). This is exactly why $j=(0,1)$ has the label
$(1+q)^2$ rather than $1+q$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.4cm, y=1cm]
  \foreach \row/\word/\wt in {0/{\Sm\Sm}/1, 1/{\Sm\Jm}/q, 2/{\Jm\Sm}/q, 3/{\Jm\Jm}/q^2} {
    \begin{scope}[yshift=-\row*1.15cm]
      \foreach \m in {0,1,2} { \node[vtx, minimum size=13pt] (n\m) at (\m,0) {\m}; }
      \node[anchor=west, font=\small] at (2.5,0) {\word\qquad $\wt$};
    \end{scope}
  }
  % SS
  \draw[stepc, thick, -{Stealth}] (1.85,0.18) to[bend right=40] (1.15,0.18);
  \draw[stepc, thick, -{Stealth}] (0.85,0.18) to[bend right=40] (0.15,0.18);
  % SJ: step 2->1, jump 1->j_1=0
  \draw[stepc, thick, -{Stealth}] (1.85,-0.97) to[bend right=40] (1.15,-0.97);
  \draw[jumpc, thick, -{Stealth}] (0.85,-1.33) to[bend left=40] (0.15,-1.33);
  % JS: jump 2->j_2=1, step 1->0
  \draw[jumpc, thick, -{Stealth}] (1.85,-2.48) to[bend left=40] (1.15,-2.48);
  \draw[stepc, thick, -{Stealth}] (0.85,-2.12) to[bend right=40] (0.15,-2.12);
  % JJ
  \draw[jumpc, thick, -{Stealth}] (1.85,-3.63) to[bend left=40] (1.15,-3.63);
  \draw[jumpc, thick, -{Stealth}] (0.85,-3.63) to[bend left=40] (0.15,-3.63);
\end{tikzpicture}
\caption{The four down-walks for $j=(0,1)$: steps in blue above, jumps in red below. Because $j_2=1$, the jump from
$2$ lands where the step does, but it is a different move. The weights add up to $(1+q)^2$, the label of this vertex.}
\label{fig:walks}
\end{figure}

So the left side of Theorem~\ref{thm:main} counts the pairs $(j,P)$, with $j$ a sequence as above and $P$ a down-walk
for $j$, each with weight $q^{J(P)}$. For $n=2$ there are seven such pairs, as there should be: three for $j=(0,0)$
(the walks \Sm\Sm, \Sm\Jm\ and \Jm, since the jump from $2$ lands straight on $0$) and four for $j=(0,1)$. To prove
the theorem, we match these pairs with the graphs of $G_n$ so that jumps match paths.

\section{The bijection}\label{sec:bijection}

\subsection*{Two kinds of graph}
Look at the largest vertex $n$ of a graph $G\in G_n$. Either something points to $n$ (or $n$ has a loop), or nothing
does, and then $n$ is the first vertex of a path. These are the two cases of the bijection, and they correspond to the
two possible first moves of a down-walk from $n$: a step, or a jump.

\begin{itemize}
\item \emph{$n$ is not the start of a path.} Then $n$ sits after some vertex $x$ (if $x\to n$), or $n$ is a loop. Take
$n$ out and close the gap: if $x\to n\to y$, replace it by $x\to y$; if $x\to n$ and nothing follows $n$, just delete
the arrow; if $n$ is a loop, delete it. What remains is a graph $H\in G_{n-1}$, and we remember $x$, using $x=0$ for a
loop. Going back, $H$ and $x\in\{0,1,\dots,n-1\}$ tell us exactly how to put $n$ in again (Figure~\ref{fig:caseS}): for
$x\ge1$, replace the arrow $x\to y$ leaving $x$, if there is one (possibly $y=x$), by $x\to n\to y$, and otherwise add
$x\to n$; for $x=0$, make $n$ a loop.
Nothing changes in the number of paths: $n$ was not a start, and closing the gap does not create one.
\item \emph{$n$ starts a path} $n\to x_1\to x_2\to\cdots\to x_r$, with $r\ge0$. Remove the whole path. The other
$k=n-1-r$ vertices carry a graph from $G_k$, once we rename them $1,\dots,k$ in increasing order. Going back, we need
that graph and the ordered list $x_1,\dots,x_r$ of distinct vertices from $\{1,\dots,n-1\}$ (Figure~\ref{fig:caseJ}).
This time the number of paths goes down by exactly one.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
  % loop
  \begin{scope}
    \node[vtx] (a) at (0,0) {1}; \node[vtx] (b) at (0.9,0) {2}; \node[newvtx] (n) at (1.8,0) {4}; \node[vtx] (c) at (2.7,0) {3};
    \draw[arr] (a) -- (b); \path (n) edge[arr, loop above, min distance=7mm] (n);
    \node[font=\small] at (1.35,-0.8) {$x=0$: a loop};
  \end{scope}
  % middle
  \begin{scope}[xshift=4.3cm]
    \node[vtx] (a) at (0,0) {1}; \node[newvtx] (n) at (0.9,0) {4}; \node[vtx] (b) at (1.8,0) {2}; \node[vtx] (c) at (2.7,0) {3};
    \draw[arr] (a) -- (n); \draw[arr] (n) -- (b);
    \node[font=\small] at (1.35,-0.8) {$x=1$: between $1$ and $2$};
  \end{scope}
  % end
  \begin{scope}[xshift=8.6cm]
    \node[vtx] (a) at (0,0) {1}; \node[vtx] (b) at (0.9,0) {2}; \node[newvtx] (n) at (1.8,0) {4}; \node[vtx] (c) at (2.7,0) {3};
    \draw[arr] (a) -- (b); \draw[arr] (b) -- (n);
    \node[font=\small] at (1.35,-0.8) {$x=2$: at the end};
  \end{scope}
\end{tikzpicture}
\caption{Inserting the new vertex $4$ (shaded) into $H=\{1\to2,\ 3\}$, after $x$. The fourth choice, $x=3$, gives
$1\to2$ and $3\to4$. In every case $4$ is not the start of a path, and the number of paths is that of $H$.}
\label{fig:caseS}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
  \node[newvtx] (n) at (0,0) {6};
  \node[vtx] (x1) at (1,0) {4};
  \node[vtx] (x2) at (2,0) {1};
  \draw[arr] (n) -- (x1); \draw[arr] (x1) -- (x2);
  \node[vtx] (p) at (3.8,0) {2}; \node[vtx] (r) at (5.1,0) {3}; \node[vtx] (s) at (6.3,0) {5};
  \draw[arr] (p) to[bend left=40] (r); \draw[arr] (r) to[bend left=40] (p);
  \path (s) edge[arr, loop above, min distance=7mm] (s);
  \draw[densely dotted, ink] (3.3,-0.6) rectangle (6.8,1.05);
  \node[font=\small] at (5.05,-1.0) {$H$ on $\{2,3,5\}$, renamed $\{1,2,3\}$};
  \node[font=\small] at (1,-1.0) {the path from $6$};
\end{tikzpicture}
\caption{When $6$ starts a path, here $6\to4\to1$, removing that path leaves a graph on the other vertices, which we
rename in increasing order. The ordered list $(4,1)$ is the extra information.}
\label{fig:caseJ}
\end{figure}

\subsection*{Encoding an ordered list}
How many ordered lists $x_1,\dots,x_r$ of distinct elements of $\{1,\dots,n-1\}$ are there? There are $n-1$ choices for
$x_1$, then $n-2$ for $x_2$, and so on down to $n-r=k+1$ choices for $x_r$. These are exactly the ranges of the values
$j_{n-1},j_{n-2},\dots,j_{k+1}$: the value $j_m$ lies in $\{0,\dots,m-1\}$, which has $m$ elements. So we can encode the
list as follows: $j_{n-1}$ says that $x_1$ is the element of rank $j_{n-1}+1$ (in increasing order) in
$\{1,\dots,n-1\}$; $j_{n-2}$ says that $x_2$ is the element of rank $j_{n-2}+1$ among the $n-2$ elements still
unused; and so on. Every list arises from exactly one choice of these values. For the path $6\to4\to1$ of
Figure~\ref{fig:caseJ}, $n=6$ and $k=3$, and $(j_5,j_4)=(3,0)$: rank $4$ in $\{1,\dots,5\}$ gives $x_1=4$, then rank
$1$ among the unused $\{1,2,3,5\}$ gives $x_2=1$, and $\{2,3,5\}$ is left for $H$.

The key observation is that a down-walk that jumps from $n$ to $k$ never reads $j_{k+1},\dots,j_{n-1}$: after the jump
it only ever looks at $j_1,\dots,j_k$. Those unread values are free, and there are exactly enough of them to name the
rest of the path that starts at $n$.

\subsection*{The map}
We define a map $\Theta_n$ from pairs $(j,P)$ to graphs in $G_n$, one vertex at a time. Let $\Theta_0$ give the empty
graph. For $n\ge1$:

\begin{description}
\item[Case S] ($P$ starts with a step). Let $P'$ be the rest of $P$, a down-walk from $n-1$ for $(j_1,\dots,j_{n-1})$.
Build $H=\Theta_{n-1}\big((j_1,\dots,j_{n-1}),P'\big)$, and insert $n$ into $H$ after $x=j_n$, as in
Figure~\ref{fig:caseS} (a loop if $j_n=0$). The walk never reads $j_n$ in this case, so it is free to name $x$.
\item[Case J] ($P$ starts with a jump, to $k=j_n$). Let $P'$ be the rest of $P$, a down-walk from $k$ for
$(j_1,\dots,j_k)$. Decode the unread values $j_{n-1},\dots,j_{k+1}$ into an ordered list $x_1,\dots,x_r$ ($r=n-1-k$) as
above. Build $H=\Theta_k\big((j_1,\dots,j_k),P'\big)$, place it on the $k$ elements of $\{1,\dots,n-1\}$ not in the
list (renaming $1,\dots,k$ to these in increasing order), and add the path $n\to x_1\to\cdots\to x_r$.
\end{description}

\begin{theorem}\label{thm:bij}
$\Theta_n$ is a bijection from the pairs $(j,P)$ to $G_n$, and the number of jumps in $P$ equals the number of paths
in $\Theta_n(j,P)$. In particular Theorem~\ref{thm:main} holds.
\end{theorem}

\begin{proof}
We use induction on $n$; for $n=0$ both sides have one element. Suppose the statement holds below $n$.

\emph{Case S against graphs in which $n$ is not a start.} The pairs $(j,P)$ whose walk starts with a step are the same
as triples $\big((j_1,\dots,j_{n-1}),P',x\big)$ with $x=j_n$ anything in $\{0,\dots,n-1\}$. By induction, the first two
entries correspond to the graphs $H\in G_{n-1}$, with jumps matching paths. And the graphs in which $n$ is not a start
correspond to the pairs $(H,x)$, by inserting and removing $n$ as described above. Composing, Case S is a bijection onto
these graphs. The first move is a step, which has weight $1$, and inserting $n$ does not change the number of paths, so
jumps still match paths.

\emph{Case J against graphs in which $n$ is a start.} Fix the length $r$ of the path from $n$, and put $k=n-1-r$. The
pairs $(j,P)$ whose walk jumps first to $k$ are the same as triples: a pair $\big((j_1,\dots,j_k),P'\big)$, and the
free values $j_{k+1},\dots,j_{n-1}$. By induction the pair corresponds to a graph $H\in G_k$, and the free values
correspond to the ordered lists $x_1,\dots,x_r$. On the other side, a graph in which $n$ starts a path of length $r$ is
the same as such an $H$ together with such a list. So Case J is a bijection onto these graphs. The jump adds one to the
number of jumps and the path from $n$ adds one to the number of paths, so they still match.

Every pair falls into exactly one case and every graph into exactly one kind, so $\Theta_n$ is a bijection. Summing
$q^{J(P)}$ over all pairs gives the sum of the labels at height $n$ (Lemma~\ref{lem:walks}), and summing $q^{u(G)}$
over all graphs gives $g_n(q)$.
\end{proof}

\section{An example}\label{sec:example}

Take $n=5$, the sequence $j=(0,1,1,2,3)$ and the down-walk $P=\Jm\Sm\Sm\Sm$: from $5$ jump to $j_5=3$, then step to $2$,
$1$ and $0$. It has one jump, so it contributes $q$ to the label of this vertex.

The first move is a jump to $k=3$, so $r=5-1-3=1$, and the single unread value $j_4=2$ names $x_1$: the element of rank
$3$ in $\{1,2,3,4\}$, which is $3$. So the path from $5$ is $5\to3$, and the graph on the other vertices $\{1,2,4\}$ is
$H=\Theta_3\big((0,1,1),\Sm\Sm\Sm\big)$, renamed by $1\mapsto1$, $2\mapsto2$, $3\mapsto4$.

To find $H$, unwind the steps from the bottom (Figure~\ref{fig:example}). At $1$ the step has $j_1=0$, so $1$ is a loop.
At $2$ the step has $j_2=1$, so $2$ goes in after $1$: the loop opens into the $2$-cycle $1\to2\to1$. At $3$ the step
has $j_3=1$, so $3$ goes in after $1$: the cycle becomes $1\to3\to2\to1$. Renaming $3$ as $4$ and adding the path,
\[
  \Theta_5(j,P)=\{\,1\to4\to2\to1,\quad 5\to3\,\},
\]
a $3$-cycle and one path, matching the single jump.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
  \begin{scope}
    \node[newvtx] (a) at (0,0) {1};
    \path (a) edge[arr, loop above, min distance=7mm] (a);
    \node[font=\scriptsize, align=center] at (0,-1) {step at $1$,\\ $j_1=0$: loop};
  \end{scope}
  \draw[-{Stealth}, grid, line width=2pt] (0.8,0) -- (1.5,0);
  \begin{scope}[xshift=2.5cm]
    \node[vtx] (a) at (0,0) {1}; \node[newvtx] (b) at (1.3,0) {2};
    \draw[arr] (a) to[bend left=40] (b); \draw[arr] (b) to[bend left=40] (a);
    \node[font=\scriptsize, align=center] at (0.65,-1) {step at $2$,\\ $j_2=1$: after $1$};
  \end{scope}
  \draw[-{Stealth}, grid, line width=2pt] (4.3,0) -- (5.0,0);
  \begin{scope}[xshift=6cm]
    \node[vtx] (a) at (0,0) {1}; \node[newvtx] (c) at (0.8,0.7) {3}; \node[vtx] (b) at (1.6,0) {2};
    \draw[arr] (a) -- (c); \draw[arr] (c) -- (b); \draw[arr] (b) -- (a);
    \node[font=\scriptsize, align=center] at (0.8,-1) {step at $3$,\\ $j_3=1$: after $1$};
  \end{scope}
  \draw[-{Stealth}, grid, line width=2pt] (8.2,0) -- (8.9,0);
  \begin{scope}[xshift=9.9cm]
    \node[vtx] (a) at (0,0) {1}; \node[vtx] (c) at (0.8,0.7) {4}; \node[vtx] (b) at (1.6,0) {2};
    \draw[arr] (a) -- (c); \draw[arr] (c) -- (b); \draw[arr] (b) -- (a);
    \node[newvtx] (f) at (2.7,0.35) {5}; \node[vtx] (t) at (3.6,0.35) {3};
    \draw[arr] (f) -- (t);
    \node[font=\scriptsize, align=center] at (1.8,-1) {jump at $5$ to $3$, $j_4=2$:\\ path $5\to3$, rename $3\mapsto4$};
  \end{scope}
\end{tikzpicture}
\caption{Building $\Theta_5\big((0,1,1,2,3),\Jm\Sm\Sm\Sm\big)$. The new vertex at each stage is shaded.}
\label{fig:example}
\end{figure}

It is worth seeing the whole of the smallest interesting case. For $n=2$ the seven pairs go to the seven graphs of
Figure~\ref{fig:g2} as in Table~\ref{tab:n2}.

\begin{table}[ht]
\centering
\begin{tabular}{>{$}c<{$}>{$}c<{$}>{$}l<{$}>{$}c<{$}}
\toprule
j & P & \Theta_2(j,P) & \text{weight}\\
\midrule
(0,0) & \Sm\Sm & \text{loops at }1\text{ and }2 & 1\\
(0,1) & \Sm\Sm & 1\to2\to1 & 1\\
(0,0) & \Sm\Jm & 1\text{ alone, loop at }2 & q\\
(0,1) & \Sm\Jm & 1\to2 & q\\
(0,0) & \Jm & 2\to1 & q\\
(0,1) & \Jm\Sm & \text{loop at }1,\ 2\text{ alone} & q\\
(0,1) & \Jm\Jm & 1\text{ and }2\text{ alone} & q^2\\
\bottomrule
\end{tabular}
\caption{The bijection for $n=2$.}
\label{tab:n2}
\end{table}

\section{Counting cycles as well}\label{sec:cycles}

Where do the cycles of $\Theta_n(j,P)$ come from? One fact about removing a vertex covers both cases. Take a graph in
$G_n$, delete $n$, and join its predecessor to its successor when it has both and they are not $n$ itself. A longer path becomes a shorter path and
a longer cycle a shorter cycle, so the number of paths and the number of cycles stay the same unless $n$ was a whole
component: a vertex on its own was one path, and a loop was one cycle. In Case J, $n$ starts a path, and
removing that whole path removes no cycle, so the cycles are those of $H$. In Case S, inserting $n$ after $x$ and deleting it again gives back $H$, and $n$
is a loop exactly when $x=0$. So:

\begin{corollary}\label{cor:cycles}
The number of cycles of $\Theta_n(j,P)$ equals the number of steps of $P$ taken from a vertex $m$ with $j_m=0$.
Consequently, if the factorial tree is labelled by
\[
  a_0=1,\qquad a_m=t^{[j_m=0]}\,a_{m-1}+q\,a_{j_m},
\]
where $t^{[j_m=0]}$ is $t$ when $j_m=0$ and $1$ otherwise, then the labels at height $n$ add up to
\[
  \sum_{G\in G_n}q^{u(G)}\,t^{c(G)},
\]
where $c(G)$ is the number of cycles of $G$.
\end{corollary}

\begin{proof}
The argument above, by induction on $n$, shows that the cycles are counted by the steps from vertices with $j_m=0$.
The proof of Lemma~\ref{lem:walks} applies unchanged to the new labels, with a factor $t$ for each such step, and then
Theorem~\ref{thm:bij} gives the sum.
\end{proof}

In the example of Section~\ref{sec:example}, the only step from a vertex with $j_m=0$ is the step at $1$, and the graph
has one cycle. Putting $q=0$ leaves only the walks with no jumps, that is the graphs with no paths, which are the
permutations of $\{1,\dots,n\}$; the corollary then says that the steps from vertices with $j_m=0$ count cycles of
permutations, a form of the classical fact that $t(t+1)\cdots(t+n-1)$ counts permutations by their cycles.

The graph side of the corollary is classical. The graphs in $G_n$ are the Laguerre configurations of Foata and Strehl
\cite{FS}, who weight paths and cycles in exactly this way and show that
$\sum_{G\in G_n}q^{u(G)}t^{c(G)}=n!\,L_n^{(t-1)}(-q)$, with $L_n^{(\alpha)}$ the Laguerre polynomial
\cite[Proposition 3.1]{FS}. What the corollary adds is the reading of this polynomial on the factorial tree.

\section{Remarks}\label{sec:remarks}

\begin{enumerate}
\item Counting by the first move of the walk, and by the vertex $n$ of the graph, both sides, written $S_n(q)$ with
$S_0=1$, satisfy
\[
  S_n=n\,S_{n-1}+q\sum_{k=0}^{n-1}\frac{(n-1)!}{k!}\,S_k,
\]
the factor $(n-1)!/k!$ counting the free values $j_{k+1},\dots,j_{n-1}$ on one side and the ordered lists on the other.
The bijection is this recurrence made concrete.
\item The number of graphs in $G_n$ with $p$ paths is $\binom np^2(n-p)!$: a graph with $p$ paths has $n-p$ arrows, so
choose the $n-p$ vertices with an arrow out, the $n-p$ vertices with an arrow in, and a matching between them. Wallner
\cite[Section 6]{Wa} studies objects from the compression of trees (nodes on level $p$ of decompressed binary chains,
in the terms defined there) whose exponential generating function, $\big(e^{qx/(1-x)}-1\big)/(1-x)$, is that of our pairs $(j,P)$ without the terms free of $q$;
his binary chains correspond to our sequences $j$ \cite[Remark 6.2]{Wa}. He shows without generating functions that there
are $n!\binom np/p!$ of them on level $p$ \cite[Proposition 6.1]{Wa}, by a marking argument that covers each object $p!$
times. Since $n!\binom np/p!=\binom np^2(n-p)!$, his count agrees with ours coefficient by coefficient. The two
families are identified directly: by \cite[Lemma 5.1]{Wa} a node on level $p$ is a path from the top of the chain that
uses $p-1$ pointers, so cutting a down-walk with $p\ge1$ jumps just before its last jump gives such a node, and
conversely a node is completed to a walk by taking its pointer and then stepping down to $0$. Together with the
elementary count of graphs, Wallner's proposition therefore already gives a proof of Theorem~\ref{thm:main} without
generating functions, by a marking argument that covers each object $p!$ times. The bijection above is different in
kind: it matches each walk with a specific graph, and it carries the cycles too.
\item At $q=1$ the theorem says that the sum of the labels at height $n$ is the number of these graphs, the problem of
Ulam that Kac solved \cite{Kac}. Bonner \cite[Section~3.4]{Bo} asks for a correspondence between the branches of the
Ulam-Kac tree and the injective partial self-maps, and leaves it open; Theorem~\ref{thm:bij} gives one.
\end{enumerate}

\emph{Verification.} Two programs that share no code check the results exhaustively. The first (Claude) runs
$\Theta_n$ on every pair $(j,P)$ for $n\le7$, checks that it is a bijection onto $G_n$ carrying jumps to paths, and
checks Corollary~\ref{cor:cycles} object by object for $n\le6$. The second (Codex), written from this note alone,
enumerates the pairs and the graphs separately for $n\le8$, checks that $\Theta_n$ is injective and onto with both
statistics preserved, and checks the tree labels, Table~\ref{tab:n2}, the example of Section~\ref{sec:example} and the
closed forms of Section~\ref{sec:remarks}. Planted errors in each program (six and seven) are rejected. The whole argument is also
formalised in Lean~4 with Mathlib, using only the standard axioms: Lemma~\ref{lem:walks}, Theorem~\ref{thm:bij}
(injective, onto, and jumps to paths), Corollary~\ref{cor:cycles}, and Theorem~\ref{thm:main} as the case $t=1$.

\emph{Use of AI.} The bijection and its proof were found with Anthropic's Claude (Opus 5.5), which also wrote the
first verification program and the Lean formalisation and drafted this note. OpenAI's Codex (GPT-6.1) checked the
proof independently, wrote the second verification program, and refereed the note; its reports led to the comparison
with Wallner and with Foata and Strehl. The author directed the work and is responsible for its content.

\end{document}